\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,geometry,fancyhdr}
\usepackage{xcolor}
\definecolor{deep}{RGB}{15,81,89}
\definecolor{ink}{RGB}{21,32,46}
\definecolor{soft}{RGB}{73,98,109}
\newcommand{\PaperColor}[1]{\color{#1}}
\usepackage[unicode=true,hypertexnames=false,hidelinks,bookmarksopen=true]{hyperref}
\hypersetup{pdfauthor={Zhi-Hong Sun},
  pdftitle={Ramanujan-type supercongruences involving C(2k,k) squared times C(4k,2k)},
  pdfsubject={Three-point interpolation and algebraic transformations}}
\newcommand{\PaperBookmark}[2]{\pdfbookmark[0]{#1}{#2}}
\newcommand{\PaperTarget}[1]{%
  \raisebox{2\baselineskip}[0pt][0pt]{\hypertarget{paper.#1}{}}}
\newcommand{\PaperLink}[2]{\hyperlink{paper.#1}{#2}}
\newcommand{\ExternalLink}[2]{\href{#1}{#2}}
\newcounter{papersection}
\newcommand{\sect}[2]{\par\addvspace{7pt}\stepcounter{papersection}\PaperBookmark{#1. #2}{sec.\arabic{papersection}}\noindent{\large\PaperColor{deep}\bfseries #1\quad #2}\par\nobreak\vspace{2pt}}
\newcommand{\subt}[1]{\par\addvspace{4pt}\noindent{\bfseries\PaperColor{deep}#1}\quad}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Mendusic}{Men\dj{}u\v{s}i\'{c}}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\tr}{^{\mathsf t}}

\newcommand{\e}{\varepsilon}
\newcommand{\fr}{\mathcal F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\PaperTag}[2]{%
  \expandafter\gdef\csname PaperNumber@#1\endcsname{#2}%
  \PaperTarget{eq:#1}\tag{#2}\label{eq:#1}}
\DeclareRobustCommand{\PaperRef}[1]{%
  \ifcsname PaperNumber@#1\endcsname
    \PaperLink{eq:#1}{\textup{(\csname PaperNumber@#1\endcsname)}}%
  \else
    \eqref{eq:#1}%
  \fi}
\expandafter\gdef\csname PaperNumber@B.1\endcsname{B.1}
\newcommand{\setmath}{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
\setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Ramanujan-type supercongruences\\[3pt]
involving $\binom{2k}{k}^{\!2}\binom{4k}{2k}$}
\author{Zhi-Hong Sun}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries\PaperColor{deep}\@title\par}
    \vspace{9pt}
    {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\PaperColor{ink}\setmath
\maketitle

\begin{abstract}
We give a uniform proof of five Ramanujan-type supercongruences
modulo $p^3$ for both split and inert primes. For example, for every
prime $p\not=2,3,11$ we obtain
$$\sum_{k=0}^{p-1}(26390k+1103)
\frac{\binom{2k}k^2\binom{4k}{2k}}
{396^{4k}}\equiv 1103\Big(\frac{-2}p\Big)p\pmod {p^3},$$
where $\leg{\cdot}$ denotes the Legendre symbol. Three-point interpolation
recovers a Frobenius matrix modulo $p^3$. Derivatives of algebraic
transformations give the linear weights, and the action of Frobenius on
two isotropic lines determines the signs.
\end{abstract}

\begingroup\small
\par
\endgroup

\medskip
\PaperBookmark{Main theorem and background}{main}
\noindent\textbf{Theorem.}\quad Put
\[
 u_k=\binom{2k}{k}^{\!2}\binom{4k}{2k}=\frac{(4k)!}{(k!)^4}\qquad(k\ge0).
\]
For each row of the following table and every prime $p>3$ with $p\nmid M$, we have
\begin{equation}
 \sum_{k=0}^{p-1}(\alpha k+\beta)\frac{u_k}{M^k}
 \equiv\beta p\leg{-d}\pmod{p^3}.
 \PaperTag{1}{1}
\end{equation}
\[
\setlength{\arraycolsep}{11pt}\renewcommand{\arraystretch}{1.13}
\begin{array}{c|r|r|r|c}
 n&M&\alpha&\beta&d\\ \hline
  5&12^4&10&1&2\\
 11&1584^2&280&19&11\\
 25&-6635520&644&41&5\\
 29&396^4&26390&1103&2\\
 37&-199148544&21460&1123&1
\end{array}
\]
The index $n$ specifies the algebraic transformation used in the proof.
Throughout, $z_0=M^{-1}$ and $R(z)=1-256z$.

\subt{The conjectures.}For $n=5$, Z.-W.~Sun's Conjecture~5.7
in~\cite{Euler} and Conjecture~A16(ii) in~\cite{Open} predict a stronger
congruence. Setting $a=1$ and multiplying the normalized sum by $p$,
one obtains the conjectural refinement
\[
 \sum_{k=0}^{p-1}(10k+1)\frac{u_k}{12^{4k}}
 \equiv p\leg{-2}-\frac{p^3}{48}E_{p-3}\left(\frac14\right)\pmod{p^4},
\]
where $E_j(x)$ denotes the Euler polynomial. The first row of~\PaperRef{1}
is its reduction modulo $p^3$.

The cases $n=11$ and $n=25$ are the weighted congruences in
\cite[Conjectures A18 and A25]{Open}, respectively. For $n=11$ we use
quadratic reciprocity in the form
$\bigl(\frac{p}{11}\bigr)=\bigl(\frac{-11}{p}\bigr)$.

The rows $n=29$ and $n=37$ include the congruences proposed by
Zudilin~\cite[(23) and (22)]{Zud}, respectively. Indeed, in terms of the
rising factorial $(a)_k$ we have
\[
 u_k=256^k\frac{(1/2)_k(1/4)_k(3/4)_k}{(k!)^3},\qquad
 396^4=256\cdot99^4,\qquad 199148544=256\cdot882^2.
\]
The two original ranges are $p>11$ and $p>7$, respectively.
 
\subt{Previous results.}Chisholm, Deines, Long, Nebe and Swisher
\cite[Theorem~1]{CDLNS} proved a general congruence modulo $p^2$ for
weighted hypergeometric sums at certain points of complex multiplication
(CM). Beukers' modular method
\cite[Theorem 1.22]{Beu} gives weighted supercongruences under a splitting
condition and additional hypotheses. For the five rows of~\PaperRef{1},
the author proved the split cases in
\cite[Theorems 6.6, 6.9, 6.11, 6.10 and 6.8]{SunII}, respectively.
In the order of the table, the relevant conditions are
\[
 \leg{-10}=1,\qquad \leg{-22}=1,\qquad \leg{-1}=1,\qquad
 \leg{-58}=1,\qquad \leg{-37}=1.
\]
A stronger result for the first row appears in a preprint of
Pineda Montoya and \Mendusic{}~\cite[Theorem~A, Table~1, row~4]{PM}.
For $S(m)=\sum_{k=0}^{m-1}(10k+1)u_k/12^{4k}$, taking their multiplier
to be $1$ gives
\[
 \frac{20736\{S(p)-p\leg{-2}S(1)\}}{24p^3}\in\Z_p.
\]
Since $S(1)=1$ and $p>3$, this implies~\PaperRef{1} for $n=5$.

A general result of \Mendusic{} and Pineda Montoya
\cite[Corollary~3.4]{MP} also treats quartic CM fibres at both split
and inert primes under its local hypotheses. To compare normalizations,
write $u(1-u)/64=z_0$ and $b=2u-1$, so $b^2=R(z_0)$. Their constant
coefficient $\alpha_u$ is defined by a CM eigenline. At a prime covered
by their corollary with $b$ a unit, setting the multiplier to $1$ in
their equation~(3.4) gives
\[
 \sum_{k=0}^{p-1}(\alpha_u+bk)u_k z_0^k
 \equiv p\leg{-D}\sigma(\alpha_u)\pmod{p^3},
\]
where $\sigma$ denotes arithmetic Frobenius and the CM endomorphism
squares to $[-D]$. To apply this result one would need to verify the
endomorphism hypothesis and identify $\alpha_u/b$ with $\beta/\alpha$.
Indeed, $\sigma(b)/b=\leg{R(z_0)}$, so multiplication by $\alpha/b$
would give the desired sign if $D R(z_0)$ and $d$ were in the same
square class. The identities in Appendix~C suggest the choices
$D=10,22,25,58,37$, respectively. We obtain the weights and signs directly
from algebraic transformations and a quadratic form, without using
a comparison with crystalline cohomology.

\subt{Plan of the proof.}Sections~1 and~2 relate the sum in~\PaperRef{1} to a Frobenius matrix
at $z_0$. Sections~3--5 construct a transformation whose two arguments
coincide at $z_0$ and recover the weight $\alpha k+\beta$ from its
derivatives. The degree-five transformation gives the first row directly
and the third by composition. Sections~6 and~7 determine the scalar by
which Frobenius acts on the resulting one-dimensional quotient.
Appendix~D gives a second proof of the first row using a transformation
of degree seven.

\subt{Primes in the general argument.}For $n=5,11,25,29,37$, respectively,
take the cutoffs $5,11,7,11,7$ and denote them by $p_0(n)$.
Appendix~C verifies~\PaperRef{1} directly for the
seven admissible pairs with $3<p\le p_0(n)$ and for the primes in the
finite sets $\mathcal S_n$ listed there. Throughout Sections~1--7 and
Appendices~A and~B we may therefore assume
\[
 p>p_0(n),\qquad p\notin\mathcal S_n.
\]
In particular, $p\ge7$ and $n,\alpha,M,R(z_0)$ are $p$-adic units.

\sect{1}{The differential equation and its quadratic form}
Put $\theta=z\,d/dz$ and $Jf=(f,\theta f,\theta^2 f)\tr$. Define
\[
 F(z)=\sum_{k\ge0} u_k z^k,\qquad f_p(z)=\sum_{k=0}^{p-1}u_k z^k,\qquad
 \mathcal L=\theta^3-4z(4\theta+1)(4\theta+2)(4\theta+3).
\]
The recurrence
\[
 k^3 u_k=4(4k-3)(4k-2)(4k-1)u_{k-1}\qquad(k\ge1)
\]
gives $\mathcal L F=0$. This third-order equation is the symmetric square of
\[
 R(z)\theta^2 v=128z\theta v+12zv.
\]
Indeed, differentiation gives $\mathcal L(v^2)=0$ for every solution $v$. For the power series
solution with $v(0)=1$, uniqueness gives $F=v^2$. Reduction of order yields a second
solution $vt$, where
\[
 \theta t=\frac{1}{\sqrt{R(z)}F(z)},\qquad t=\log z+O(z).
\]
We choose each formal square root by its constant term, here $\sqrt{R(0)}=1$.

Set $D_m=\diag(1,m,m^2)$ and $U=(JF,J(Ft),J(Ft^2/2))$. Then
\[
 \theta U=\mathcal M(z)U,\qquad
 \mathcal M(z)=\begin{pmatrix}0&1&0\\0&0&1\\
 24z/R(z)&176z/R(z)&384z/R(z)\end{pmatrix}.
\]
For a column vector $b=(b_0,b_1,b_2)\tr$, define
\[
 Q_z(b)=R(z)(b_1^2-2b_0b_2)+256z\,b_0b_1+48z\,b_0^2 .
\]
The differential system gives $\theta Q_z(Ub)=0$ and $\theta\det U=(\operatorname{tr}\mathcal M)\det U$.
The leading terms at $z=0$ determine the constants, giving
\begin{equation}
 Q_z(Ub)=b_1^2-2b_0b_2,\qquad \det U=R(z)^{-3/2}.
 \PaperTag{2}{2}
\end{equation}

\sect{2}{The matrix from three-point interpolation}
Let $e_0,e_1,e_2$ be the standard basis vectors. We first define an exact
matrix $\Phi$ and then recover its reduction modulo $p^3$ by interpolation.
The block factorization and the convergence argument are given in
Appendices~A and~B. Set
\[
 u_j(x)=\frac{\prod_{i=1}^{4j}(4x+i)}{\prod_{i=1}^j(x+i)^4},\qquad
 V_j(T)=u_j(pT)\,(1,j+pT,(j+pT)^2)\tr.
\]
Formally at $z=0$, put $\Phi(z)=U(z)D_pU(z^p)^{-1}$ with $\log(z^p)=p\log z$.
The convergent expansion in Appendix~B, equation~\PaperRef{B.1}, shows that modulo
each $p^N$ the entries of $\Phi$ are rational functions with denominators
that are powers of $R(z^p)$. In particular it gives
\begin{equation}
 \Phi(z)\,(1,T,T^2)\tr\equiv\sum_{0\le j<p}z^j V_j(T)\pmod{p^3}.
 \PaperTag{3}{3}
\end{equation}
Modulo $p^3$ the right-hand side is a polynomial of degree at most two
in $T$. Since $2$ is a unit, its values at $0,1,2$ determine its three
coefficients, hence the three columns of $\Phi$ modulo $p^3$. In particular,
$\Phi e_0\equiv J f_p\pmod{p^3}$. The coefficient of $T^i$ in $V_j(T)$
is divisible by $p^i$ for $j<p$, so $\Phi e_i$ is divisible by $p^i$
for $i=0,1,2$.

For $p$-adic units $z,w,R(z)$ with $w\equiv z^p\pmod p$, define
\begin{equation}
 \Psi(z,w)=\Phi(z)\sum_{j\ge0}\frac{(z^p/w-1)^j}{j!}L_j(w),\quad
 L_0=I,\quad L_{j+1}=\theta L_j+L_j(\mathcal M-jI).
 \PaperTag{4}{4}
\end{equation}
Since $L_j(w)U(w)=w^j U^{(j)}(w)$, this Taylor expansion formally represents
$U(z)D_p U(w)^{-1}$. The denominators of $L_j$ are powers of $R$, and
$j-v_p(j!)\to\infty$. Thus~\PaperRef{4} converges without requiring $U$ itself to converge at a unit.

Set $\Pi=\Psi(z_0,z_0)$. The scalar coefficients for $j=1,2$ in~\PaperRef{4} are divisible by $p,p^2$,
respectively. The first two coordinates of $L_1e_0$ vanish, as do the first coordinates
of $L_2e_0$ and $L_1e_2$. The divisibility properties of the columns and the bound $j-v_p(j!)\ge3$
for $j\ge3$ now give
\begin{equation}
 \Pi e_0\equiv Jf_p(z_0)\pmod{p^3},\qquad \Pi e_1\in p\Z_p^3,\qquad \Pi e_2\in p^2\Z_p^3.
 \PaperTag{5}{5}
\end{equation}
For the exact matrix $\Pi$ we also have
\begin{equation}
 Q_{z_0}(\Pi b)=p^2Q_{z_0}(b),\qquad \det \Pi=p^3\leg{R(z_0)} .
 \PaperTag{6}{6}
\end{equation}
The first identity follows from~\PaperRef{2} by the formal Taylor argument
at the end of Appendix~B. Since $R(z_0)\ne0$, the form $Q_{z_0}$ is
nondegenerate, so $(\det\Pi)^2=p^6$. To determine the sign, use
\[
 \frac{\det\Phi}{p^3}=R(z)^{3(p-1)/2}\left(\frac{R(z^p)}{R(z)^p}\right)^{3/2},
\]
which follows formally from~\PaperRef{2}. The column divisibilities give
the integrality of $p^{-3}\det\Phi$. Since $R(z^p)\equiv R(z)^p\pmod p$,
the last factor is given by the binomial series congruent to $1$ modulo $p$.
Thus the formula extends to $z=z_0$ by Appendix~B. The Taylor matrix
in~\PaperRef{4} is congruent to $I$ modulo $p$. We obtain
$\det\Pi/p^3\equiv R(z_0)^{3(p-1)/2}\pmod p$, which gives the second
identity in~\PaperRef{6} by Euler's criterion.

\sect{3}{The algebraic correspondences}
For $n=5,11,29,37$ take $\ell=n$. For $n=25$ take $\ell=5$ and compose the
transformation with itself. We construct $P=P_\ell$ by finite integer arithmetic.
Appendix~C gives the checks for each value of $\ell$.

\subt{Construction.}Put $D=\ell(\ell+1)$ and
\[
 T(q)=q^{-1}\prod_{k=1}^{D}(1+q^k)^{-24}.
\]
Start with $P=A^{\ell+1}+B^{\ell+1}$. For $j=\ell,\ell-1,\ldots,0$ and, within each step,
$i=j,j-1,\ldots,0$, take the current polynomial and set
\[
 c=-[q^{-\ell j-i}]P(T(q),T(q^\ell)).
\]
Add $cA^iB^j$ to $P$, and also $cA^jB^i$ if $i\ne j$. The two monomials have
pole orders $i+\ell j$ and $j+\ell i$, so each update cancels the indicated coefficient
without changing any earlier one. This defines a symmetric polynomial in $\Z[A,B]$.
We use the following checks on its coefficients.
\begin{equation}
 P(A,0)=A^{\ell+1},\qquad [A^\ell B^\ell]P=-1,\qquad [A^{\ell-1}B^\ell]P=-24\ell.
 \PaperTag{7}{7}
\end{equation}
\subt{The differential identity.}Write $P_{ij}=(A\partial_A)^i(B\partial_B)^jP$,
$a=P_{10}$, $b=P_{01}$ and $e=P_{20}$. Set
\[
\begin{aligned}
 N&=b^2P_{20}-2abP_{11}+a^2P_{02},\qquad
 J_0=b^2P_{20}-a^2P_{02},\\
 K_3&=b^3P_{30}-3ab^2P_{21}+3a^2bP_{12}-a^3P_{03},\\
 U_1&=(A+64)^2,\qquad V_1=(B+64)^2,\\
 \mathcal C&=48a^2b^2(AV_1b^2-BU_1a^2)+U_1V_1(2abK_3-3NJ_0).
\end{aligned}
\]
The polynomial check that provides the transformation is
\begin{equation}
 P\mid \mathcal C\qquad\text{in }\Z[A,B].
 \PaperTag{8}{8}
\end{equation}
\subt{Specialization.}Let $\omega,\omega'$ be the two roots of
$Z^2-(M-128)Z+4096=0$, in either order. Put
\[
 \rho=\begin{cases}1,&n=5,11,29,\\-1,&n=25,37,\end{cases}
 \qquad E_\rho=A\partial_A+\rho B\partial_B.
\]
The map $Z\mapsto Z/(Z+64)^2$ takes both roots to $z_0$. Indeed, the
equation defining the roots is $(Z+64)^2=MZ$. For $n\ne25$ use $(A_0,B_0)=(\omega,\omega')$ if $\rho=1$ and
$(A_0,B_0)=(\omega,\omega)$ if $\rho=-1$. At this point we have
\begin{equation}
 P=E_\rho P=0,\qquad \alpha(B_0+64)E_\rho^2P+2\beta(B_0-64)b=0.
 \PaperTag{9a}{9a}
\end{equation}
For $n=25$ evaluate $P_5$ and its derivatives at $(\omega,-64)$. We obtain
\begin{equation}
 P=a=0,\quad \alpha(\omega+64)(P_{30}b-3P_{11}e)+3\beta(\omega-64)be=0.
 \PaperTag{9b}{9b}
\end{equation}
The elements $b$ in~\PaperRef{9a} and $be$ in~\PaperRef{9b} are units for the primes under
consideration. The two roots lie in the ring of integers $\mathcal O$ of an unramified
extension of $\Q_p$ of degree at most two, since the discriminant $M(M-256)$ is a unit.
Both roots and their sums and differences with $64$ are units, as
\[
 \omega\omega'=4096,\quad
 (\omega+64)(\omega'+64)=64M,\quad
 (\omega-64)(\omega'-64)=-64(M-256).
\]

\sect{4}{The branch at infinity and the transformation}
\subt{A formal branch.}Use a fresh parameter $q=1/A$, independent of the series
used to construct $P$. Setting $B=q^{-\ell}V$ gives
\[
 q^D P(q^{-1},q^{-\ell}V)=V^\ell(V-1)+O(q).
\]
The simple root $V=1$ lifts uniquely to $V\in1+q\Z[[q]]$. This defines the branch
$B=q^{-\ell}(1+O(q))$, on which $b\sim q^{-D}$ and $a\sim-\ell q^{-D}$.

\subt{Irreducibility.}Over an algebraically closed field of characteristic zero or
$p$, a factor of $P$ vanishing on this branch has $A$-degree at least $\ell$. Otherwise
its monomials would have distinct pole orders $i+\ell j$. Since $P$ is monic in $A$,
a nonconstant complementary factor must be linear in $A$ and can be taken monic.
By $P(0,B)=B^{\ell+1}$ it must be $A-cB^j$, with $c\ne0$ and $0\le j\le \ell+1$.
The case $j=0$ contradicts monicity in $B$. For $j\ge1$, the highest powers of $B$
in $P(cB^j,B)$ come from comparing $j(\ell+1)$ and $\ell(j+1)$, forcing $j=\ell$ and
$c=1$. By~\PaperRef{7} and symmetry the coefficient of $B^{D-1}$ in
$P(B^\ell,B)$ is $-24\ell$. It is nonzero in both characteristics,
since $p>3$ and $p\nmid n$. This excludes the last possible factor and
proves absolute irreducibility.

\subt{The differential equation.}Work in characteristic zero. On $P=0$ put
\[
 X=\frac A{(A+64)^2},\quad Y=\frac B{(B+64)^2},\quad
 s(A)=\frac{A-64}{A+64},\quad
 \Delta=bA\partial_A-aB\partial_B .
\]
We have $\Delta P=0$, $\Delta=-bq\,d/dq$ on our branch, and
$\sqrt{R(X)}=s(A)$, $\sqrt{R(Y)}=s(B)$. Thus $s_Z=-\Delta\log Z/\sqrt{R(Z)}$
gives $s_X=b$ and $s_Y=-a$. The chain rule in Section~1 gives
$\Delta^2v(Z)=(\Delta\log s_Z)\Delta v(Z)+12Zs_Z^2v(Z)$. Consequently
$w_Z=v(Z)/\sqrt{s_Z}$ satisfies $\Delta^2w_Z=I_Zw_Z$ with
\[
 I_Z=12Zs_Z^2-\tfrac12\Delta^2\log s_Z+\tfrac14(\Delta\log s_Z)^2.
\]
To compare the two coefficients, first note that
\[
 N=b\Delta a-a\Delta b,\qquad J_0=b\Delta a+a\Delta b,\qquad \Delta N=K_3.
\]
In the last identity the terms from differentiating the factors $a,b$ in $N$
cancel in pairs. Since $\Delta\log(a/b)=N/(ab)$, it follows that
\[
 I_X-I_Y=12(Xb^2-Ya^2)+\frac{2abK_3-3NJ_0}{4a^2b^2}
 =\frac{\mathcal C}{4a^2b^2U_1V_1}.
\]
Thus~\PaperRef{8} gives $I_X=I_Y$.

The Wronskian $w_X\Delta w_Y-w_Y\Delta w_X$ is constant. Choose the square
roots so that $w_X\sim q^{D/2}$ and $w_Y\sim q^{D/2}/\sqrt\ell$. The terms of
order zero in the Wronskian cancel, so it vanishes. Hence $w_X=\sqrt\ell\,w_Y$.
After squaring, we obtain the first identity below. The relation
$\Delta t(Z)=-s_Z/F(Z)$ then gives $\Delta(t(Y)-\ell t(X))=0$. Since
$Y/X^\ell\sim1$, the constant is zero. We have proved
\[
 F(Y)=\frac{-a}{\ell b}F(X),\qquad t(Y)=\ell t(X).
\]
Here $-a/b=d\log B/d\log A$ by implicit differentiation.

\subt{Composition.}Write $B=\mathcal B_\ell(q)=q^{-\ell}V(q)$ for this branch. For $n\ne25$
take $B=\mathcal B_n(q)$. For $n=25$ take $C=\mathcal B_5(q)$ and $B=\mathcal B_5(1/C)$. Applying the
degree-$5$ formula twice multiplies the logarithmic derivatives by the chain rule.
With $A=q^{-1}$, $X=A/(A+64)^2$ and $Y=B/(B+64)^2$ at the two endpoints,
we obtain in all five cases
\begin{equation}
 F(Y)=gF(X),\qquad t(Y)=nt(X),\qquad
 r=\frac{d\log B}{d\log A},\qquad g=r/n .
 \PaperTag{10}{10}
\end{equation}

\sect{5}{The endpoint curve and the weights}
For $n\ne25$ use $P_n(A,B)=0$. For $n=25$ use
\[
 P_5(A,C)=0,\qquad H(A,B,C)=\frac{P_5(B,C)-P_5(A,C)}{B-A}=0.
\]
The quotient is monic of degree five in $B$. The branch of Section~4 satisfies
both equations since $B\sim q^{-25}$ differs from $A=q^{-1}$.

\subt{Irreducibility of the second equation.}Let $k$ be algebraically closed of
characteristic zero or $p$. Embed the function field of $P_5(A,C)=0$ in $k((u))$
using $C=u^{-1}$ and $A=\mathcal B_5(u)$ by symmetry. A further solution of $P_5(B,C)=0$
is $B=w^{-1}$ with $\mathcal B_5(w)=u^{-1}$. Indeed, writing $w=u^{1/5}v$ gives
$v^5=V(u^{1/5}v)$ with simple initial root $v=1$. This $B$ has $u$-valuation
$-1/5$, so it differs from $A$ and satisfies $H=0$. The valuations of
$1,B,\ldots,B^4$ are distinct modulo $\Z$, giving linear independence over $k((u))$.
Thus $H$ is irreducible over the first function field. By monicity, the coordinate ring is a
domain, free of rank $6\cdot5=30$ over $k[A]$. Its localization over $k(A)$ is
a field. Thus the branch of Section~4 embeds the ring in $k((q))$, since
$A=q^{-1}$ is transcendental.

\subt{The common value.}For $n\ne25$ take $O=(A_0,B_0)$ as in~\PaperRef{9a}.
For $n=25$ take $O=(\omega,\omega,-64)$ in the order $(A,B,C)$. In every case
$X(O)=Y(O)=z_0$. Let $\mathcal J$ denote the Jacobian determinant with respect
to $B$ or $(C,B)$. For $n\ne25$, $\mathcal J(O)=b/B_0$. For $n=25$,
$H(O)=a/\omega=0$ and symmetry gives
\[
 H_A(O)=H_B(O)=\tfrac12\partial_1^2 P_5(\omega,-64)=\frac{e}{2\omega^2},
 \qquad \mathcal J(O)=\frac b{-64}\frac{e}{2\omega^2}.
\]
Thus $\mathcal J(O)$ is a unit. With $\partial=d/d\log A$ on the curve, set
\[
 \delta=\frac{-\partial}{r\,s(B)},\qquad h=\delta\log X=\frac{s(A)}{r s(B)},
 \qquad \kappa=\delta\log g=-\frac{\partial r}{s(B)r^2}.
\]
\subt{The weights.}For $n\ne25$, differentiating $P_n(A,B)=0$ gives $a+rb=0$, so $r(O)=\rho$.
A second differentiation gives
\[
 0=P_{20}+2rP_{11}+r^2P_{02}+b\,\partial r.
\]
At $O$ the first three terms sum to $E_\rho^2P$. Thus~\PaperRef{9a} gives
$\kappa(O)=E_\rho^2P/(b\,s(B_0))=-2\beta/\alpha$.

For $n=25$, $\partial C=0$ and $H_A=H_B$ at $O$ give $r(O)=-1=\rho$.
Write $A=\omega\exp(x)$, $C=-64\exp(y(x))$, $B=\omega\exp(z(x))$, with
$y(0)=z(0)=0$. Then $z'=r$. Differentiating $P_5(A,C)=0$ at zero gives
\[
 y'=0,\qquad e+by''=0,\qquad P_{30}+3P_{11}y''+by'''=0.
\]
Since $P_5(B,C)=0$ and $b\ne0$, uniqueness of the implicit solution gives
$y(z(x))=y(x)$. Differentiating three times at zero yields
$y'''(0)z'(0)^3+3y''(0)z'(0)z''(0)=y'''(0)$, since $y'(0)=0$.
As $z'(0)=-1$ and $y''(0)=-e/b\ne0$, this gives
\[
 z''(0)=-\frac{2y'''(0)}{3y''(0)}
 =-\frac23\left(\frac{P_{30}}e-\frac{3P_{11}}b\right).
\]
Thus $\kappa(O)=-z''(0)/s(\omega)=-2\beta/\alpha$ by~\PaperRef{9b}.
In all cases $s(A)=-\rho s(B)$ at $O$, so
\begin{equation}
 g(O)=\rho/n,\qquad h(O)=-1,\qquad \kappa(O)=-2\beta/\alpha .
 \PaperTag{11}{11}
\end{equation}

\sect{6}{Frobenius transport}
Since $\delta\log Y=1$, applying $\delta$ twice to~\PaperRef{10} gives
\begin{equation}
 U(Y)=ghK U(X)D_n,\qquad
 K=\frac1h\begin{pmatrix}
 1&0&0\\
 \kappa&h&0\\
 \delta\kappa+\kappa^2&2h\kappa+\delta h&h^2
 \end{pmatrix}.
 \PaperTag{12}{12}
\end{equation}
Let $W=(\beta,\alpha,0)$ and $K_0=K(O)$. By~\PaperRef{11},
\[
 WK_0=(-\beta-\alpha\kappa(O),\alpha,0)=W.
\]
In the order of the theorem, the values of $\kappa(O)$ are
\[
 -\frac15,\qquad -\frac{19}{140},\qquad -\frac{41}{322},\qquad
 -\frac{1103}{13195},\qquad -\frac{1123}{10730}.
\]
The diagonal entries of $K_0$ are $-1,1,-1$, so the eigenvalue $1$ is simple.

\subt{The ring of specialization.}Let $\sigma$ be the Frobenius automorphism of
the unramified extension in Section~3. Take the coordinate ring over $\mathcal O$ of the equations of Section~5. Invert
$A,B,A\pm64,B\pm64,\mathcal J$, and then $r$ to obtain $S$. Implicit
differentiation using $\mathcal J^{-1}$ defines $\partial$ on the first localization,
so $r$ belongs to it. All elements inverted are units at $O$ and $\sigma O$.
For $n=25$ no inversion of $C+64$ or $B-A$ is needed. The branch of Section~4 gives an injection
\[
 \widehat S=\varprojlim_j S/p^j S\ \longrightarrow\
 \varprojlim_j(\mathcal O/p^j\mathcal O)((q)).
\]
Indeed, modulo $p$ this follows by irreducibility and the transcendence of $q^{-1}$.
Every denominator therefore has invertible image modulo $p$ in the Laurent series
field. If the expansion of an element of $S$ vanishes modulo $p^j$, the element
lies in $pS$. Dividing by $p$ and using induction proves the claim.

\subt{Frobenius lift.}In $\widehat S$ take $A^*=A^p+\sigma(\omega)-\omega^p$.
Lift the remaining coordinates uniquely from $B^p$ or $(C^p,B^p)$ modulo $p$ to
a solution of the same equations with first coordinate $A^*$. Hensel's lemma
applies since the Jacobian determinant reduces to $\mathcal J^p$. At $O$ the
lift evaluates to $\sigma O$ by uniqueness. On the formal branch it is given by
substitution of $q^*=1/A^*$ for $q$, again by uniqueness.

\subt{Transport.}A star denotes substitution of the lifted coordinates after all
differentiations have been performed. For
$Z=X,Y$ the ratio $Z^p/Z^*$ lies in $1+p\widehat S$, with expansion in
$1+pq\mathcal O[[q]]$ since $X\sim q$, $Y\sim q^n$ and $q^*/q^p\in 1+pq\mathcal O[[q]]$.
Use $\log q^*=p\log q+\log(q^*/q^p)$. The Taylor series
in~\PaperRef{4} converges $p$-adically in $\widehat S$. On the branch,
$L_j(Z^*)$ is regular at $q=0$, so the $j$th Taylor term has $q$-order
at least $j$. The formal substitution is therefore valid coefficient
by coefficient. Applying~\PaperRef{12} at both sets of coordinates and
using $D_nD_p=D_pD_n$ gives
\begin{equation}
 \Psi(Y,Y^*)K^*=\frac{gh}{g^*h^*}K\Psi(X,X^*).
 \PaperTag{13}{13}
\end{equation}
Indeed, on the branch $\Psi(Y,Y^*)=U(Y)D_pU(Y^*)^{-1}$. Substituting both
expressions from~\PaperRef{12} cancels the two factors $D_n$ and leaves
$U(X)D_pU(X^*)^{-1}=\Psi(X,X^*)$ on the right of $K$.
The injection proves~\PaperRef{13} in $\widehat S$. At $O$ the four
arguments $X,Y,X^*,Y^*$ all equal $z_0$, since $z_0\in\Q$. Also
$gh=-\rho/n$ at both $O$ and $\sigma O$. Hence the scalar in~\PaperRef{13}
is $1$ and $\Pi\,\sigma(K_0)=K_0\Pi$. Since $W$ is rational and $\Pi$ is
invertible, $W\Pi$ and $W$ are nonzero left eigenvectors of $\sigma(K_0)$
for the simple eigenvalue $1$. Thus
\[
 W\Pi=\mu W,\qquad \mu\in\Q_p^\times .
\]

\sect{7}{The two isotropic lines and the sign}
On $L=\ker W$, put $\lambda=\beta/\alpha$. Since $b_1=-\lambda b_0$, we have
\[
 Q_{z_0}(b)=2R(z_0)b_0(\gamma b_0-b_2),\qquad
 \gamma=\tfrac12\left(\lambda^2+\frac{z_0(48-256\lambda)}{R(z_0)}\right).
\]
Thus the two isotropic lines of $L$ are generated by $v_0=e_2$ and
$v_1=(1,-\lambda,\gamma)\tr$. Since $L$ is $\Pi$-invariant,~\PaperRef{6} implies that
$(\Pi v_0,\Pi v_1)$ equals $(c v_0,e v_1)$ or $(c v_1,e v_0)$. In either case
$ce=p^2$ by $Q_{z_0}(v_0+v_1)=-2R(z_0)\ne0$. By~\PaperRef{5}, $c\in p^2\Z_p$ and
$e\in\Z_p$, so $e$ is a unit. Comparing the first coordinates of
$\Pi v_1\equiv\Pi e_0\pmod p$ gives
\begin{equation}
 \det(\Pi|_L)=
 \begin{cases}
 p^2,& f_p(z_0)\not\equiv0\pmod p,\\
 -p^2,& f_p(z_0)\equiv0\pmod p.
 \end{cases}
 \PaperTag{14}{14}
\end{equation}
\subt{The square factor.}Work modulo $p$. Appendix~B gives $F(z)=f_p(z)F(z^p)$,
so $JF=(Jf_p)F(z^p)$ and $Q_z(Jf_p)=0$ by~\PaperRef{2}. Since
$v_p(u_k)=\lfloor4k/p\rfloor$ for $k<p$, the degree of $f_p$ is $m=\lfloor p/4\rfloor$.
If $c\in\overline{\F}_p$ is a root of multiplicity $j$ with $R(c)\ne0$,
write $f_p=(z-c)^jG_0$.
The coefficient of $(z-c)^{2j-2}$ in the quadratic identity gives
$R(c)c^2 G_0(c)^2j(2-j)=0$. Since $f_p(0)=1$ and $1\le j\le m<p$, we get $j=2$.
Only $1/256$ can have odd multiplicity. Taking degrees and using
$f_p(0)=R(0)=1$, we obtain
\[
 f_p=R^\e G^2,\qquad G(0)=1,\qquad \e\in\{0,1\},\quad \e\equiv m\pmod2 .
\]
The square root of $f_p/R^\e$ with constant term $1$ is unique.
It is therefore fixed by the Frobenius action on its coefficients, so
$G\in\F_p[z]$. If $G(z_0)=0$, this root is simple since
$R(z_0)\ne0$ in $\F_p$.

\subt{The multiplier.}On the formal branch, reduce~\PaperRef{10} modulo $p$. Since
$F(Z^p)=F(Z)^p$, the block congruence implies
\[
 f_p(Y)=F(Y)^{1-p}=g^{1-p}f_p(X).
\]
Now $R(X)/R(Y)=s(A)^2/s(B)^2=(nhg)^2$. Taking square roots yields
\begin{equation}
 G(Y)=\eta G(X),\qquad \eta=(nh)^\e g^{(1-p)/2+\e}.
 \PaperTag{15}{15}
\end{equation}
Both sides have constant term $1$ since $nh,g\sim1$ on the branch. By the injection modulo $p$,
\PaperRef{15} holds on the curve. Using~\PaperRef{11} we get, in $\F_p$,
\[
 \eta(O)=(-\rho)^\e(\rho n)^{(p-1)/2}=\leg{-\tau n},\qquad
 \tau=\begin{cases}2,&\rho=1,\\1,&\rho=-1.\end{cases}
\]
Indeed, $(-1)^\e=(-1)^m=\leg{-2}$ by considering $p$ modulo $8$.
If $G(z_0)\ne0$, evaluation of~\PaperRef{15} gives $\eta(O)=1$.
If $G(z_0)=0$, apply $\delta$ to~\PaperRef{15} before evaluating at $O$.
The term $(\delta\eta)G(X)$ vanishes there. Since $\delta Y=Y$ and
$\delta X=hX$, cancellation of $z_0G'(z_0)\ne0$ gives
$1=\eta(O)h(O)=-\eta(O)$.

It follows from~\PaperRef{14} that $\det(\Pi|_L)=p^2\leg{-\tau n}$. By~\PaperRef{6}
and the square factors in Appendix~C, the multiplier on the quotient by $L$ is
\[
 \mu=\frac{\det\Pi}{\det(\Pi|_L)}=p\leg{-\tau nR(z_0)}=p\leg{-d}.
\]
Finally,~\PaperRef{5} gives
\[
 \sum_{k=0}^{p-1}(\alpha k+\beta)u_k z_0^k=WJf_p(z_0)
 \equiv W\Pi e_0=\mu\beta\pmod{p^3}.\qquad\square
\]

\sect{Appendix A}{Block factorization of the factorial ratio}
We prove the factorization used in Section~2. Write $\Z_p\langle T\rangle$ for the ring of power series whose coefficients lie in $\Z_p$ and tend to zero. These series converge on $\Z_p$ and reduce to polynomials modulo every $p^N$.

\subt{A finite difference.}Define
\[
 L(T)=\log\prod_{i=1}^{p-1}\left(1+\frac{pT}{i}\right)
 =\sum_{r\ge1} \frac{(-1)^{r-1}p^r}{r}\,H_r T^r,\qquad
 H_r=\sum_{i=1}^{p-1}i^{-r}.
\]
Inversion permutes the nonzero residues modulo $p$, so $H_2\equiv\sum_{i=1}^{p-1}i^2\equiv0\pmod p$. Pairing $i$ with $p-i$ gives
\[
 2H_1=\sum_{i=1}^{p-1}\bigl(i^{-1}+(p-i)^{-1}\bigr)
 \equiv-pH_2\equiv0\pmod{p^2}.
\]
Let $S_r$ be the polynomial satisfying $S_r(0)=0$ and $S_r(T+1)-S_r(T)=T^r$. Set
\[
 S(T)=\sum_{r\ge1}\frac{(-1)^{r-1}p^r}{r}\,H_r S_r(T).
\]
To bound the denominators, express $T^r$ as an integral linear combination of the falling factorials $T^{\underline{k}}=T(T-1)\cdots(T-k+1)$. Since
\[
 (T+1)^{\underline{k+1}}-T^{\underline{k+1}}=(k+1)T^{\underline{k}},
\]
the coefficients of $S_r$ have valuation at least $-\lfloor\log_p(r+1)\rfloor$. Thus each coefficient of the $r$th summand of $S$ has valuation at least
\[
 r-v_p(r)-\lfloor\log_p(r+1)\rfloor+v_p(H_r).
\]
For $r=1,2$ the congruences above give a lower bound of $3$. For $r\ge3$ the bound is at least $3$ and tends to infinity with $r$, since $p\ge7$. Hence
\[
 S\in p^3\Z_p\langle T\rangle,\qquad S(T+1)-S(T)=L(T).
\]
Replacing $i$ by $p-i$ in the product gives $L(-1-T)=L(T)$. Thus $S(T)$ and $-S(-T)$ have the same forward difference and initial value, so they agree at every nonnegative integer. As $p^j\to0$ in $\Z_p$, uniqueness of power series gives $S(T)=-S(-T)$. Put
\[
 E(T)=\exp\bigl(S(4T)-4S(T)\bigr).
\]
The exponent is odd and its linear term vanishes, so $E(T)\in1+p^3T^3\Z_p\langle T\rangle$.

\subt{Separating multiples of $p$.}In $u_{pm}(px)$ the factors indexed by multiples of $p$ give $u_m(x)$. Grouping the remaining factors in blocks of length $p$ gives, for $d=1,4$,
\[
 \prod_{q=0}^{dm-1}\prod_{i=1}^{p-1}\bigl(p(dx+q)+i\bigr)
 =((p-1)!)^{dm}\exp\bigl(S(d(x+m))-S(dx)\bigr).
\]
The powers of $(p-1)!$ cancel in the ratio. Including the last $j$ steps gives
\begin{equation}
 u_{pm+j}(px)=u_m(x)\,\frac{E(m+x)}{E(x)}\,u_j\bigl(p(m+x)\bigr),
 \quad m\ge0,\quad 0\le j<p.
 \PaperTag{A.1}{A.1}
\end{equation}
This identity holds near $x=0$, where we expand the rational function $u_m(x)$.

\sect{Appendix B}{From the block formula to the interpolation matrix}
For $0\le j<p$, the denominator of $u_j(pT)$ is $\prod_{i=1}^j(pT+i)^4$,
a unit at $T=0$. In both numerator and denominator every linear factor has its
coefficient of $T$ divisible by $p$. Expanding at zero therefore gives
\[
 [T^k]V_j(T)\in p^k\Z_p^3,\qquad u_j(pm)\equiv u_j\pmod p.
\]
Setting $x=0$ in~\PaperRef{A.1} yields the congruence $u_{pm+j}\equiv u_m u_j\pmod p$ used in Section~7.

\subt{A formal parameter.}Introduce a parameter $x$ and set
\[
 \fr(z,x)=z^x\sum_{m\ge0} u_m(x)z^m,\qquad z^x=\exp(x\log z).
\]
The recurrence gives $\mathcal L\fr=x^3 z^x$. Thus the coefficients of $1,x,x^2$ solve the homogeneous equation, with respective terms of degree zero in $z$ given by $1,\log z,(\log z)^2/2$. These terms determine the formal solutions uniquely, since $(m+d/d\log z)^3$ is invertible on polynomials in $\log z$ for $m\ge1$. Hence
\[
 J\fr(z,x)\equiv U(z)(1,x,x^2)\tr\pmod{x^3}.
\]
Expand the column vector
\[
 E(T)\sum_{j=0}^{p-1}z^j V_j(T)=\sum_{k\ge0} c_k(z)T^k.
\]
Each entry of $c_k(z)$ is a polynomial over $\Z_p$ of degree less than $p$. The vectors $c_k$ tend to zero $p$-adically, and $c_k(z)\equiv0\pmod{p^3}$ for $k\ge3$.

\subt{Expressing derivatives by rational row vectors.}Set $\rho_0=(1,0,0)$ and $\rho_{k+1}=\theta\rho_k+\rho_k\mathcal M$. Each entry of $\rho_k$ lies in $\Z_p[z,1/R(z)]$, and $\theta^k y=\rho_k Jy$ for every solution $y$. Writing the index in $J\fr(z,px)$ as $pm+j$ and using~\PaperRef{A.1} and $E(x)\equiv1\pmod{x^3}$, we obtain
\[
 \begin{aligned}
 J\fr(z,px)&\equiv \sum_{m\ge0} u_m(x)(z^p)^{m+x}
               \sum_{k\ge0}c_k(z)(m+x)^k\\
 &\equiv\sum_{k\ge0}c_k(z)
        \left.\theta_w^k\fr(w,x)\right|_{w=z^p}\\
 &\equiv \left(\sum_{k\ge0} c_k(z)\rho_k(z^p)\right)
         U(z^p)(1,x,x^2)\tr\pmod{x^3}.
 \end{aligned}
\]
Only finitely many $m$ contribute to each power of $z$. Since $(m+x)^k$ has coefficients in $\Z_p$ and $c_k\to0$, we may interchange the sums coefficientwise. Comparing the first three coefficients in $x$ and multiplying on the right by $U(z^p)^{-1}$ gives
\begin{equation}
 \Phi(z)=U(z)D_pU(z^p)^{-1}=\sum_{k\ge0}c_k(z)\rho_k(z^p).
 \PaperTag{B.1}{B.1}
\end{equation}
This is the required convergent expansion in rational functions. Only the first three terms survive modulo $p^3$. Since $\rho_0,\rho_1,\rho_2$ are the standard basis rows,~\PaperRef{3} follows. Explicitly, put $V(T)=\sum_{j=0}^{p-1}z^jV_j(T)$. Since $2$ is a unit, three-point interpolation gives
\[
 \Phi(z)(1,T,T^2)\tr\equiv
 \tfrac12(T-1)(T-2)V(0)+T(2-T)V(1)+\tfrac12 T(T-1)V(2)\pmod{p^3}.
\]

\subt{Specialization at units.}Modulo $p^N$ the right-hand side
of~\PaperRef{B.1} is a finite sum in $\Z_p[z,1/R(z^p)]$.
An identity between such expressions can be checked at $z=0$ as a
formal series, since clearing denominators gives a polynomial identity.
It then holds at every $z$ for which $R(z^p)$ is a unit. This applies
for every $N$, and hence to the exact identities in the completed ring.
In particular,~\PaperRef{2} and the definition of $\Phi$ give
\[
 Q_z(\Phi(z)b)=p^2Q_{z^p}(b).
\]
Here we use $Q_z(U(z)D_p b)=p^2(b_1^2-2b_0b_2)$.

For an independent formal variable $s$ put
$\mathcal H(w,s)=\sum_{j\ge0}L_j(w)s^j/j!$. Taylor's identity
$\mathcal H(w,s)U(w)=U(w(1+s))$ and~\PaperRef{2} give
\[
 Q_{w(1+s)}\bigl(\mathcal H(w,s)b\bigr)=Q_w(b).
\]
Each coefficient in $s$ is rational in $w$, with possible poles only
at $R(w)=0$. At the units of Section~2, $R(w)$ is a unit and the
series converges for $s=z^p/w-1\in p\Z_p$. Substitution and the
preceding identity for $\Phi$ give
$Q_z(\Psi(z,w)b)=p^2Q_w(b)$. Taking $z=w=z_0$ proves the first part
of~\PaperRef{6} without evaluating the fundamental matrix $U$ at a unit.

\sect{Appendix C}{Verification by finite integer arithmetic}
The following computations verify the identities and the exceptional
cases used in the proof. The accompanying file \texttt{anc/verify.py}
reproduces them with exact integer and rational arithmetic. It can be
run with \texttt{python anc/verify.py} using Python 3.9 or later and the
standard library.

\subt{Constructing the polynomial.}Only powers through $q^D$ of $(qT(q))^r$
are needed. For $0\le r\le \ell+1$ let $U_{r,k}=[q^k](qT(q))^r$. Logarithmic
differentiation gives
\[
 U_{r,0}=1,\qquad kU_{r,k}=r\sum_{i=1}^k L_i U_{r,k-i},\qquad
 L_i=24\sum_{d\mid i}d(-1)^{i/d}.
\]
Keep the coefficients of $q^{-m}$ for $0\le m\le D$ in the current
$P(T(q),T(q^\ell))$. Each addition of $cA^iB^j$ updates these coefficients by
\[
 c\sum_{k+\ell t=i+\ell j-m}U_{i,k}U_{j,t}\qquad(k,t\ge0).
\]
After the last step they are all zero. The resulting polynomials satisfy~\PaperRef{7}.
The table gives their sizes and the number of positive values of $c$ used below.
\[
 \renewcommand{\arraystretch}{1.12}
 \begin{array}{c|rrrr}
 \ell&5&11&29&37\\ \hline
 D&30&132&870&1406\\
 \text{Nonzero terms of }P_\ell&27&123&843&1371\\
 6\ell+2&32&68&176&224
 \end{array}
\]

\subt{Verifying divisibility.}The total degree of $P$ is $2\ell$, with top homogeneous
part $-A^\ell B^\ell$. The Euler derivatives preserve the degree bound, so $\deg \mathcal C\le12\ell+4$.
Substitute $B=A+c$ and divide $\mathcal C(A,A+c)$ by $P(A,A+c)$ in $\Z[c][A]$.
The divisor has $A$-degree $2\ell$ and leading coefficient $-1$. Division does not
increase total degree, so the coefficients of the remainder have $c$-degree at most
$12\ell+4$.

For each integer $c=1,\ldots,6\ell+2$, form the Euler derivatives before substitution,
replacing $A^iB^j$ in $P_{rs}$ by $i^rj^s A^i(A+c)^j$ with $0^0=1$.
All $500$ univariate remainders vanish. Swapping $A$ and $B$ preserves $P$ and
negates $\mathcal C$, so divisibility holds for the corresponding negative integers as well.
At $c=0$ the numerator vanishes. These $12\ell+5$ distinct values prove~\PaperRef{8}.

\subt{Checking the weights.}Reduce powers using $\omega^2=(M-128)\omega-4096$,
with $\omega'=M-128-\omega$. To compute $P_{rs}$, multiply the coefficient
of $A^iB^j$ by $i^rj^s$ before substitution. For $E_\rho^2P$ use $(i+\rho j)^2$.
Both coefficients in the basis $1,\omega$ vanish in each required difference
in~\PaperRef{9a} and~\PaperRef{9b}.

Two calculations illustrate the different uses of $P_5$. For $n=5$, take
$\omega=10304+4608\sqrt5$ and put $c_0=2^{55}\cdot3^{12}\cdot43^2$. Direct substitution
at $(\omega,\omega')$ gives
\[
 b=-c_0\sqrt5,\quad E_1^2P_5=-4c_0/9,\quad
 s(\omega')=-4\sqrt5/9,\quad \frac{E_1^2P_5}{b\,s(\omega')}=-\frac15.
\]
For $n=25$ the factorization
\[
 P_5(A,-64)=(A+64)^2(A^2+6635648A+4096)^2
\]
explains the double root in~\PaperRef{9b}. The third derivative at this root
enters the calculation of the weight in Section~5.

\subt{The exceptional primes.}In~\PaperRef{9a} write $b=x+y\omega$ and
in~\PaperRef{9b} write $be=x+y\omega$. In either case the norm is
\[
 N_0=(x+y\omega)(x+y\omega')=x^2+(M-128)xy+4096y^2.
\]
All five norms are nonzero. Divide $|N_0|$ by each integer from $2$ to $5000$
as often as possible. The final quotient is $1$ in each case. Retaining
only the prime divisors $p>p_0(n)$ gives
\[
\begin{aligned}
 \mathcal S_{5}&=\{43\},\\
 \mathcal S_{11}&=\{17,37,181,229\},\\
 \mathcal S_{25}&=\{23\},\\
 \mathcal S_{29}&=\{13,17,19,23,29,43,71,73,131,163,211,307,331,379,\\
 &\hspace{10mm}383,509,619,719,859,907,971,1259\},\\
 \mathcal S_{37}&=\{11,13,17,29,37,47,61,67,71,83,89,97,107,139,223,\\
 &\hspace{10mm}263,307,419,443,491,811,971,1163,1283,1307\}.
\end{aligned}
\]
Each $\mathcal S_n$ contains all primes $p>p_0(n)$ dividing
$n\alpha M(M-256)$. For instance, for $n=5$ we have
$N_0=-2^{110}\cdot3^{24}\cdot5\cdot43^4$, so $43$ is the only
exceptional prime above $p_0(5)=5$.

\subt{Direct verification.}For $p>3$ with $p\nmid M$, set $v_0=1$
and use the recurrence of Section~1 modulo $p^3$ to compute
\[
 v_k=4(4k-1)(4k-2)(4k-3)(Mk^3)^{-1}v_{k-1}\qquad(1\le k<p).
\]
The factors $Mk^3$ are units, and $v_k=u_kM^{-k}$ modulo $p^3$.
For each of the $53$ pairs $(n,p)$ with $p\in\mathcal S_n$, the residue of
\[
 \sum_{k=0}^{p-1}(\alpha k+\beta)v_k-\beta p\leg{-d}
\]
is zero modulo $p^3$, with the symbol evaluated by Euler's criterion.
For example, the sums for $(n,p)=(5,43)$ and $(25,23)$ are congruent to
$43$ modulo $43^3$ and $943$ modulo $23^3$, respectively.

The same recurrence handles all admissible primes with $3<p\le p_0(n)$.
The last three columns give least nonnegative residues modulo $p^3$.
\[
\setlength{\arraycolsep}{8pt}\renewcommand{\arraystretch}{1.12}
\begin{array}{c|c|r|r|r|r}
 n&p&p^3&M^{-1}&
 \displaystyle\sum_{k=0}^{p-1}(\alpha k+\beta)v_k&
 \displaystyle\beta p\leg{-d}\\ \hline
 5&5&125&116&120&120\\
 11&5&125&96&95&95\\
 11&7&343&156&210&210\\
 25&7&343&254&287&287\\
 29&5&125&46&110&110\\
 29&7&343&107&168&168\\
 37&5&125&71&115&115
\end{array}
\]

\subt{Square factors in the sign.}Here $\tau=2$ for $n=5,11,29$ and $\tau=1$
for $n=25,37$. Direct substitution gives the following factorizations.
\[
 \setlength{\arraycolsep}{8pt}\renewcommand{\arraystretch}{1.38}
 \begin{array}{c|c|c|c}
 n&R(z_0)=1-256/M&d&c\ \text{such that }\tau nR(z_0)=dc^2\\ \hline
 5&5(4/9)^2&2&20/9\\
 11&2(70/99)^2&11&140/99\\
 25&5(161/360)^2&5&161/72\\
 29&29(1820/9801)^2&2&29\cdot1820/9801\\
 37&37(145/882)^2&1&37\cdot145/882
 \end{array}
\]
For $p>p_0(n)$ with $p\notin\mathcal S_n$, the factor $c$ is a
$p$-adic unit. This proves the last equality in the formula for $\mu$
in Section~7.

\sect{Appendix D}{A degree-seven transformation for the first row}
Here we give an independent verification of the transformation step for
\(z_0=12^{-4}=1/20736\) and \(W=(1,10,0)\). We retain \(F,v,t,U,\Psi\) and
\(\Pi=\Psi(z_0,z_0)\) from the main proof. This time the three eigenvalues
of the specialized matrix \(K\) are distinct, so their Galois action also
determines the sign. Assume \(p>7\) until the final calculation.

\subt{The two arguments.}
Write \(\dot f=u\,df/du\). Let \(m_1,m_2\) have product \(u^8\) and sum
\[
 b=64u^7+336u^6+672u^5+658u^4+336u^3+84u^2+8u.
\]
The following substitution simplifies both the discriminant and the
differentiation. Put
\[
 \begin{aligned}
 x&=2u+u^{-1},\qquad y=2u-u^{-1},\qquad
 \dot x=y,\qquad \dot y=x,\qquad y^2=x^2-8,\\
 P(x)&=8x^3+84x^2+288x+322,\qquad
 C(x)=(2x+5)(2x+9),\qquad \xi^2=C(x).
 \end{aligned}
\]
Then \(b=u^4P(x)\). The identities
\(P-2=4(x+4)^2(2x+5)\) and \(P+2=4(x+3)^2(2x+9)\) give
\[
 m_1-m_2=4u^4(x+3)(x+4)\xi.
\]
Choose \(\xi\sim-4u\) at infinity. Then \(m_2\sim64u^7\) and \(m_1\sim u/64\).
With \(q=1/(4u)\), set
\[
 Z(w)=\frac{w}{16(4w+1)^2},\quad r(w)=\frac{4w-1}{4w+1},\quad
 X=Z(m_1)\sim q,\quad Y=Z(m_2)\sim q^7 .
\]
As \(P'=24(x+3)(x+4)\), differentiating the sum and product gives
\begin{equation}
 A=\frac{\dot m_1}{m_1}=4+T,\qquad
 B=\frac{\dot m_2}{m_2}=4-T,\qquad
 T=\frac{\dot b-4b}{m_1-m_2}=\frac{6y}{\xi},\qquad g=\frac{B}{7A}.
 \PaperTag{D1}{D.1}
\end{equation}
Here \(A\to1\) and \(B\to7\). We shall prove
\begin{equation}
 F(Y)=gF(X),\qquad t(Y)=7t(X). \PaperTag{D2}{D.2}
\end{equation}

\subt{How to find \(b\).}
The second identity suggests a short way to recover the coefficients.
Write \(t(Z(w))=-\log(256w)+\lambda(1/w)\) with \(\lambda(0)=0\).
For \(s=1/u\), put \(m_1=u\gamma/64,\ m_2=64u^7/\gamma\), where
\(\gamma=1+O(s)\). Then \(t(Y)=7t(X)\) requires
\[
 8\log\gamma=7\lambda(64s/\gamma)-\lambda(s^7\gamma/64).
\]
The coefficient of \(s^j\) on the right uses \(\gamma\) only through
degree \(j-1\). Computing through degree seven and retaining the polynomial
part of \(m_1+m_2\) gives the stated \(b\). The verification below is exact.

\subt{The differential equation.}
We have \(R(Z(w))=r(w)^2,\ wZ'(w)/Z(w)=-r(w)\) and \(wr'(w)=128Z(w)\).
The equation for \(v\) therefore becomes
\((w\,d/dw)^2v(Z(w))=12Z(w)v(Z(w))\). It follows that
\(f=v(X)/\sqrt A\) satisfies \(\ddot f=I_X f\), where
\[
 I_X=12XA^2-\frac{\ddot A}{2A}+\frac{3\dot A^2}{4A^2}.
\]
For \(v(Y)/\sqrt{B/7}\), replace \(X,A\) by \(Y,B\) to obtain \(I_Y\).

\subt{A polynomial check of degree at most seven.}
Write
\[
 G=x^2+16x+36,\qquad H=2x^2+11x+16,\qquad V=6+4x-3x^2-x^3.
\]
From \PaperRef{D1} we obtain, with primes denoting derivatives in \(x\),
\[
 AB=16-T^2=\frac{28G}{C},\qquad
 \dot T=\frac{42H}{\xi^3},\qquad
 \ddot T=\frac{42y}{\xi^5}\left(H'C-\tfrac32 HC'\right).
\]
Also \((4m_1+1)(4m_2+1)=1+4b+16u^8=u^4G^2\). Bringing \(X\) and \(Y\)
to a common denominator gives
\[
 \begin{aligned}
 16G^4(X-Y)&=-4xy(x^2-4)(x+3)(x+4)\xi,\\
 16G^4(X+Y)&=P(x)(x^4-8x^2+8)+16 .
 \end{aligned}
\]
Expanding in powers of \(x\) verifies both identities below.
\[
 \begin{aligned}
 &12\bigl(P(x)(x^4-8x^2+8)+16\bigr)\\
 &\quad-x(x^2-4)(x+3)(x+4)\bigl(16C+36(x^2-8)\bigr)=4G^2V,\\
 &G\bigl(H'C-\tfrac32 HC'\bigr)+27H^2=2CV .
 \end{aligned}
\]
Using \(XA^2-YB^2=(16+T^2)(X-Y)+8T(X+Y)\), these give
\[
 12(XA^2-YB^2)=\frac{12yV}{\xi G^2}
 =\frac{4\ddot T}{AB}+\frac{12T\dot T^2}{(AB)^2}.
\]
Indeed, the first equality uses the formula for \(XA^2-YB^2\), and the second
uses the derivatives of \(T\). Since \(\dot A=-\dot B=\dot T\) and \(A+B=8\),
the difference \(I_X-I_Y\) is the leftmost expression minus the rightmost one.
Thus \(I_X=I_Y\).
The common coefficient has zero constant term at \(q=0\). Both normalized
solutions have constant term \(1\), and \(\ddot f=I_Xf\) determines every
higher coefficient successively since \(j^2\ne0\) for \(j\ge1\).
Squaring their equality proves \(F(Y)=gF(X)\).
Moreover \(\dot t(X)=-A/F(X)\) and \(\dot t(Y)=-B/F(Y)\), where a dot
acts on the composite function. As \(Y/X^7\to1\), the logarithmic constants
agree, proving \PaperRef{D2}.

\subt{The special point.}
The equation \(Z(w)=z_0\) is \(16w^2-1288w+1=0\), so the two roots have
sum \(161/2\) and product \(1/16\). Choose \(\nu^2=-2,\ \eta^2=5\) in an
unramified extension of \(\Q_p\) with ring of integers \(\mathcal O\). At
\[
 u_0=\nu/2,\qquad \xi_0=3\eta,\qquad x_0=0,\qquad y_0=2\nu,
\]
we have \(u_0^8=1/16\), \(b=161/2\) and \(m_1-m_2=36\eta\).
Evaluating the preceding formulas after differentiation gives
\begin{equation}
 \begin{aligned}
 m_1&=(161+72\eta)/4,\qquad m_2=(161-72\eta)/4,\qquad X=Y=z_0,\\
 r(m_1)&=4\eta/9=-r(m_2),\qquad T_0=4\nu/\eta,\qquad AB=112/5,\\
 \dot T&=\frac{224}{45\eta}=\frac{AB\,r(m_1)}{10}.
 \end{aligned} \PaperTag{D3}{D.3}
\end{equation}
In particular, \((4m_1+1)(4m_2+1)=324\) and
\((4m_1-1)(4m_2-1)=-320\). All factors needed below are units.

\subt{Transport on the quadratic curve.}
Use the matrix \(K\) of~\PaperRef{12} with
\[
 \delta=\frac{Y}{\dot Y}\,u\frac{d}{du},\qquad
 h=\delta\log X=\frac{r(m_1)A}{r(m_2)B},\qquad \kappa=\delta\log g.
\]
Differentiating~\PaperRef{D2} gives \(U(Y)=ghK U(X)D_7\) as in Section~6.
In the ring \(\mathcal O[u,u^{-1},\xi]/(\xi^2-C(x))\) invert
\(\xi,m_i,4m_i\pm1,A,B\) for \(i=1,2\), then take the \(p\)-adic completion.
The Laurent expansion at \(q=0\) is injective modulo \(p\), since \(C(x)\)
has a simple zero at \(u=-1/4\), with \(\dot C=-28\), and hence is not a
square in the residue field of rational functions in \(u\). All inverted
factors have unit leading coefficients. Induction by division by \(p\)
gives injectivity modulo every \(p^j\).

Let \(\sigma\) lift Frobenius on the residue field. Take
\[
 u^*=4^{p-1}u^p+\sigma(u_0)-4^{p-1}u_0^p,\qquad
 (\xi^*)^2=C(x(u^*)),\qquad \xi^*\equiv\xi^p\pmod p.
\]
The last two conditions determine \(\xi^*\) by Hensel's lemma.
At the special point this lift gives \((\sigma(u_0),\sigma(\xi_0))\).
On the chosen branch \(q^*=1/(4u^*)\) satisfies
\(q^*/q^p\in1+pq\mathcal O[[q]]\), and the same branch at \(q^*\)
gives \(\xi^*\) by uniqueness. Thus \(X^p/X^*\) and \(Y^p/Y^*\) are also
in \(1+pq\mathcal O[[q]]\). The Taylor expansions for \(\Psi\) and the
commutation of \(D_7\) with \(D_p\) give \PaperRef{13} on the branch,
hence in the completed ring.

\subt{The weight and sign.}
At the point of~\PaperRef{D3} we have \(h_0=-(4+T_0)/(4-T_0)\) and \(gh=-1/7\).
Since \(\dot Y/Y=r(m_1)B\) there,
\[
 \kappa_0=-\frac{8\dot T}{AB\,r(m_1)B}
 =-\frac{8}{10B}=\frac{h_0-1}{10}.
\]
Consequently \(WK_0=W\) and \(\Pi\,\sigma(K_0)=K_0\Pi\).
The diagonal entries \(h_0^{-1},1,h_0\) are distinct since \(T_0^2=-32/5\).
Thus \(W\Pi=\mu W\) by simplicity of the eigenvalue \(1\).
Put \(\chi=\leg{-10}\). Since \(T_0=4\nu/\eta\), Frobenius acts by
\[
 \sigma(T_0)=\leg{-2}\leg{5} T_0=\chi T_0,\qquad
 \sigma(h_0)=h_0^\chi.
\]

On \(\ker W\) the form is \(R(z_0)b_0(71b_0/6400-2b_2)\).
The two isotropic lines are generated by \(e_2\) and \((12800,-1280,71)\tr\).
The \(h_0\)-eigenspace of \(K_0\) is the line spanned by \(e_2\). By transport,
\[
 K_0\Pi e_2=\Pi\,\sigma(K_0)e_2=h_0^\chi\Pi e_2.
\]
By~\PaperRef{6}, $\Pi$ permutes the two isotropic lines in $\ker W$.
For $\chi=1$ it preserves the $h_0$-eigenline and hence both lines.
For $\chi=-1$ the nonzero vector $\Pi e_2$ has eigenvalue
$h_0^{-1}\ne h_0$, so it must lie on the other isotropic line.
Consequently $\det(\Pi|_{\ker W})=\chi p^2$ by the argument of
Section~7. Since $R(z_0)=80/81$, we obtain
\[
 \mu=p\leg{5}\leg{-10}=p\leg{-2},\qquad
 \sum_{k=0}^{p-1}(10k+1)u_k z_0^k\equiv W\Pi e_0=\mu\pmod{p^3}.
\]
For $p=7$, $z_0\equiv11\pmod{343}$ and the seven summands have residues
$1,160,196,224,147,294,0$, whose sum is $1022\equiv-7\pmod{343}$.
For $p=5$, $z_0\equiv116\pmod{125}$ and the five residues are
$1,124,20,100,0$, whose sum is $245\equiv-5\pmod{125}$.
\hfill$\square$
\clearpage
\PaperBookmark{References}{bibliography}

\medskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Zhi-Hong Sun}\\
School of Mathematics and Statistics, Huaiyin Normal University\\
Huaian, Jiangsu 223300, P.R. China\\
\emph{Email}\quad\ExternalLink{mailto:zhsun@hytc.edu.cn}{\texttt{zhsun@hytc.edu.cn}}\\
\emph{Homepage}\quad\ExternalLink{https://maths.hytc.edu.cn/szh.htm}{\texttt{https://maths.hytc.edu.cn/szh.htm}}
\end{minipage}

\end{document}